\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,tikz,microtype}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp sparse bases in finite groups and Latin hypercubes},pdfauthor={Obinna Okechukwu}}
\definecolor{sea}{HTML}{006965}
\definecolor{rust}{HTML}{A04416}
\definecolor{ink}{HTML}{172E42}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\cA}{\mathcal A}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cl}[1]{\mathcal{#1}}
\newcommand{\val}{\mathcal B}
\newcommand{\e}{\mathrm e}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\title{Sharp sparse bases in finite groups and Latin hypercubes}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A basis for a subset $A$ of a group $G$ is a set $B$ with $A\subseteq BB$. We prove the Erd\H os--Newman condition for every finite group, answering a question of Alon, Bukh and Sudakov. In every group of order $N$, the largest minimum size of a basis for at most $\sqrt N$ elements is
$(4+o(1))\sqrt N\log\log N/\log N$. A uniformly chosen set of $\lfloor\sqrt N\rfloor$ elements requires this many with high probability.

The proof uses only the Latin square property of the multiplication table. For fixed $h\ge2$ the corresponding extremal size for $\lfloor N^{1/h}\rfloor$ targets is $(h^2/(h-1)+o(1))N^{1/h}\log\log N/\log N$. The key is a dichotomy. Large intersections between rows give an inexpensive cover directly. Otherwise a second moment for witnesses containing a specified symbol shows that rare rows cover many different symbols. We extend the method to overlapping requests with unequal coordinate costs and give a deterministic polynomial-time construction for fixed $h$. For sets of integers we also determine the counting-function threshold for a uniform guarantee of a thin basis.
\end{abstract}


\section{Introduction}
In a group of order $N$, one can represent any $m$ prescribed elements as products of pairs drawn from a set of size at most $m+1$. Take the elements themselves and the identity. When $m$ is about $\sqrt N$, how much can one save by choosing both factors freely?

For a finite group $G$ put
\[
 \beta_G(A)=\min\{|B|:B\subseteq G,\ A\subseteq BB\},
 \qquad BB=\{bb':b,b'\in B\}.
\]
Factors may repeat and extra products are allowed. All logarithms are natural. Alon, Bukh and Sudakov~\cite{abs} called the first assertion below the \emph{EN-condition}. They suggested at the end of their Section~3 that it should hold for every finite group.

\begin{theorem}[Finite groups]\label{group}
Let $G$ be any group of order $N\ge3$. For every $A\subseteq G$ with $|A|\le\sqrt N$,
\begin{equation}\label{fifty}
 \beta_G(A)\le 50\sqrt N\,\frac{\log\log N}{\log N}.
\end{equation}
Uniformly over these groups,
\begin{equation}\label{four}
 \max_{|A|\le\sqrt N}\beta_G(A)
  =(4+o(1))\sqrt N\,\frac{\log\log N}{\log N}.
\end{equation}
The same asymptotic holds with probability tending to one for a uniform $\lfloor\sqrt N\rfloor$-subset of $G$.
\end{theorem}

The constant $50$ retains the original finite inequality. The constant $4$ comes from counting the possible bases and estimating how many targets each can cover. The substance of the upper bound is that every multiplication table permits the full saving predicted by that count.

\subsection{The integer problem and the group question}
Erd\H os and Newman~\cite[pp.~421--422]{en} counted the sets of integers that can lie in a sumset $B+B$ with $B$ small. For $n$ targets in $[1,n^2]$ they observed on p.~423 that most sets require at least $cn\log\log n/\log n$ entries for some $c>0$. On p.~425 they asked whether the worst case is $o(n)$. Alon, Bukh and Sudakov~\cite{abs} answered this affirmatively and obtained the order $\sqrt N\log\log N/\log N$. Their argument for a group of order $N$ uses a set $X$ with
\[
 |XX|\le3|X|,\qquad
 \sqrt N\log^2 N\le |X|\le\sqrt N\log^{10} N.
\]
Their Theorem~1.4 and Corollary~1.5 give the EN-condition in particular for solvable groups, groups with a solvable subgroup of size at least $\sqrt N\log^2 N$, and symmetric and alternating groups. Their proof uses small sets containing translates of prescribed configurations. Our argument does not require a subgroup or a set of small doubling. It leaves separate the question of a single set containing a translate of every $k$-set.

For integers, even a bounded factor in passing from residues to integers matters here. A sum modulo $N$ can lift to a target or to the target plus $N$. Copying an entire basis to account for the carry could lose the leading constant. We work directly with allowed representations. Theorem~\ref{primes} gives the same constant $4$ for integer targets, even with one prime summand apart from a bounded initial exception. Bukh, van Hintum and Keevash~\cite[\S1]{bvk} recall the order bound in the equivalent normalization of $n$ targets in $[1,n^2]$. Their main problem compares the minimum basis size of a \emph{fixed} set in different ambient domains. Here we determine the worst case over a prescribed number of targets. In their normalization the leading term in \eqref{four} becomes $2n\log\log n/\log n$.

\paragraph{Covering an entire group.}
A related problem of Rohrbach~\cite{rohrbach,rohrgroup} asks for an $h$-fold product covering $G$ itself. The volume bound then forces $|B|\ge N^{1/h}$. For two factors Kozma and Lev~\cite{kl} obtained $O(\sqrt N)$ for all finite groups. Their later work~\cite{klh} gives a product decomposition with prescribed exponents for groups whose composition factors are cyclic or alternating. A recent preprint of Yang~\cite[Theorems~1.1--1.2]{yang} reports such decompositions for all finite groups. In that setting nonnegative exponents $\alpha_i$ sum to one, and the $i$th list has size $O(N^{\alpha_i})$. In our problem the targets are given before the lists are chosen. Even the product of the list sizes can be $o(N)$, and the leading constant is governed by how many different target sets the lists can encode. None of the whole-group results is used below.

\subsection{What remains of the multiplication table}
A Latin square has every symbol exactly once in each row and column. Mark all occurrences of the requested symbols. Choosing a left list $X$ and a right list $Y$ amounts to finding a rectangle $X\times Y$ containing a mark of every requested kind. We pay $|X|+|Y|$ even when the lists intersect. In the group problem their union is a basis. The distinction from a cover in the sense of Best, Marbach, Stones and Wanless~\cite{latin} is important. There one selects entries meeting every row, column and symbol. Here rows and columns are the resources we wish to save.

There is an exact graph formulation. Keep the marked entries as edges between a row copy and a column copy of $[N]$, colored by the symbol displayed. We seek the fewest vertices inducing every requested color. This is the minimum rainbow subgraph problem studied by Matos Camacho, Schiermeyer and Tuza~\cite{mst} and Popa~\cite{popa}, restricted here to a union of edge-disjoint perfect matchings. Requiring exactly one edge per color in a chosen subgraph gives the same optimum, since surplus edges can be deleted. Tagging vertices by their side is essential for this equivalence. A common list in the group problem charges a repeated label only once.

Fix $h\ge2$ and write $d=h-1$. A Latin hypercube of order $N$ is a map from $[N]^h$ to $[N]$ that is bijective in each variable when the rest are fixed. We also allow restrictions on the inputs. Let $\cX,\cY_1,\ldots,\cY_d$ have sizes between $N^{1-o(1)}$ and $N$, with $R=|\cX|$ and $|\cY_d|=N$. Put $\cl Z=\prod_{i<d}\cY_i$, a singleton when $d=1$. For every row $x\in\cX$, target $a\in\cA$ and $z\in\cl Z$, prescribe a last coordinate
\[
 F(x,a,z)\in\cY_d.
\]
We require injectivity in each of $x,a,z_1,\ldots,z_{d-1}$ separately. A box $X\times Y_1\times\cdots\times Y_d$ covers $a$ if it contains some $(x,z,F(x,a,z))$. Solving for the last coordinate of a Latin hypercube gives such an $F$. In a group take $F(x,a,z)=(xz_1\cdots z_{d-1})^{-1}a$.

Write $m=|\cA|$, $L=\log N$. Our range of target sizes is
\begin{equation}\label{range}
 u=\log\frac{N^{1/h}L}{m}\longrightarrow\infty,\qquad u=o(L).
\end{equation}
Thus $m=N^{1/h+o(1)}$ and $m=o(N^{1/h}\log N)$. Set
\[
 \val_h(N,m)=\frac{h^2}{h-1}\frac{mu}{L}.
\]

\begin{theorem}[Sparse boxes]\label{box}
Under \eqref{range} there is a box covering $\cA$ with
\[
 |X|+\sum_{i=1}^d|Y_i|\le(1+o(1))\val_h(N,m),
 \qquad \sum_{i=1}^d |Y_i|=o(\val_h(N,m)).
\]
For every full Latin hypercube the worst-case minimum total cost is $(1+o(1))\val_h(N,m)$. The same holds for the minimum size of a single list used on every axis, charged only once. Both asymptotics hold with high probability for a uniform $m$-subset of symbols.
\end{theorem}

All estimates are uniform over the tables for given bounds on the alphabet sizes. The table is fixed before the random target set is drawn. In particular, in every group the maximum minimum size of $B$ with $A\subseteq B^h$ at $m=\lfloor N^{1/h}\rfloor$ is
\[
 \left(\frac{h^2}{h-1}+o(1)\right)N^{1/h}\frac{\log\log N}{\log N}.
\]
One can pad a shorter list of targets to this size. This proves \eqref{four} once Theorem~\ref{box} is established. Section~\ref{explicit} proves \eqref{fifty} at every order in its stated range.

\subsection{Why the constant has this form}
Consider $m=\lfloor\sqrt N\rfloor$. There are roughly $\exp(q\log(N/q))$ ways to spend a budget $q$ on a list. A particular list shows at most $q^2$ outputs. Containing $m$ random targets therefore costs about $m\log(N/q^2)$ in the logarithm of the probability. At the anticipated scale $q\asymp m\log\log N/L$ these two logarithms balance when
\[
 q\cdot\tfrac12 L\sim m\cdot 2\log\log N .
\]
For $h$ factors the corresponding terms are $(1-1/h)L$ and $hu$, giving $h^2/(h-1)$. Section~\ref{count} makes this precise.

To see why an upper bound might match, sample $b\sim\sqrt N/L$ columns. A row sees only $1/L$ requested symbols on average, but there are $N$ rows to search. A row seeing $k$ different targets saves nearly a factor $k$ if the columns can be reused. At $k\sim L/(4\log L)$ the crude probability scale $(1/L)^k/k!$ is $N^{-1/2+o(1)}$. This leaves roughly $\sqrt N$ candidate rows. Taking $k$ slightly smaller gives a power of $N$ to spare.

Two difficulties remain. Many candidate rows might cover the same few symbols, and their successes can be highly dependent. We address the first by counting witnesses through a \emph{specified} symbol. For the second we show that the most troublesome dependence has a direct use. When many rows meet a common row in many marked columns, sampling only those columns gives a cheaper cover. Otherwise we can afford the contribution of all strongly dependent pairs to a second moment.

Sections~\ref{sampling}--\ref{asym} give this proof for Latin tables. The finite estimates there retain the constants needed for \eqref{fifty}. Section~\ref{weighted} treats overlapping families of representations with different costs on different axes. Corollaries~\ref{balanced} and~\ref{budget} describe what happens when we balance the side lengths or impose separate limits on them. A preliminary selection reduces the weighted problem to sampling on one axis. This additional step also yields a polynomial-time construction for both theorems at fixed $h$ (Section~\ref{algorithm}). Section~\ref{applications} gives the integer applications.

\section{Counting the possible lists}\label{count}
We give the count with weights now. Its dependence on their product will determine the choice of sample sizes later. Charge one for a row and $W_i\ge1$ for an entry of $Y_i$. Write
\begin{equation}\label{Jdef}
 \Pi=\prod_{i=1}^d W_i,\qquad J=\log\frac{N L^h\Pi}{m^h}.
\end{equation}
In the weighted setting we assume $W_i=N^{o(1)}$, $J\to\infty$ and $J=o(L)$. With unit weights $J=hu$.

\begin{lemma}\label{lower}
In any fixed table on $h$ axes of size $N$ with alphabet $[N]$, let the targets be a uniformly random $m$-subset. For fixed $0<\epsilon<1$ put $q=\lfloor(1-\epsilon)hmJ/(dL)\rfloor$. The probability that a box of weighted cost at most $q$ covers the targets is at most
\begin{equation}\label{prob}
 (q+1)(\e hN/q)^q\left(\frac{q^h}{N\Pi}\right)^m
 =\exp\bigl((-\epsilon+o(1))mJ\bigr).
\end{equation}
For unit costs the same estimate applies to a common list of size at most $q$.
\end{lemma}
\begin{proof}
Following the counting argument of Erd\H os and Newman~\cite{en}, first choose the lists and only then the targets. Tagging an entry by its axis gives at most $\sum_{j\le q}\binom{hN}{j}$ choices. This is bounded by the first two factors of \eqref{prob} using $\binom{n}{j}\le(\e n/j)^j$. Each choice shows at most $q^h/\Pi$ symbols by bounding the side lengths separately. For a set of $t$ outputs, sampling without replacement gives probability at most $(t/N)^m$ of including all the targets among them. A common list has at most $\sum_{j\le q}\binom Nj$ choices and at most $q^h$ outputs.

Since $m,q=N^{1/h+o(1)}$, we have
\[
 \log(\e hN/q)=(d/h+o(1))L,\qquad
 \log(q^h/(N\Pi))=-J+h\log J+O_{h,\epsilon}(1).
\]
Thus the choice of the lists contributes $(1-\epsilon+o(1))mJ$ and the probability of success contributes $(-1+o(1))mJ$.
\end{proof}
No Latin property was used. Its role is to ensure that every request has sufficiently many representations and that no one coordinate accounts for too many of them.

\section{Finding useful rows}\label{sampling}
Work with the current $r$ uncovered symbols, relabeled as $\cA$. A new box may cover only part of $\cA$. We will take unions on each axis, so we may charge the full cost of each new box.

\subsection{Witnesses through a fixed symbol}
Choose integers $2\le k\le\min(b,r)$. For each $i=1,\ldots,d$ take a list of $b$ independent uniform elements of $\cY_i$, all lists independent. Repetitions are allowed. A \emph{witness} at row $x$ consists of a $k$-subset of symbols and, in each list, an injection from these symbols to the $b$ indices. It succeeds if the entries assigned to each symbol $a$ form $(z,F(x,a,z))$ in that row. Injections ensure independent tests within a witness.

Let $Z_{x,a}$ count successful witnesses at $x$ containing $a$, and put $Z_a=\sum_x Z_{x,a}$. Write $(b)_k=b(b-1)\cdots(b-k+1)$. Since the last entry for each symbol is uniform on $N$ choices,
\begin{equation}
    \nu=\E Z_{x,a}=\binom{r-1}{k-1}\frac{(b)_k^d}{N^k},
    \qquad \mu=\E Z_a=R\nu. \label{mean}
\end{equation}
For $h=2$, a witness is simply a choice of $k$ marks in a row with distinct sampled positions. Higher dimensions use exactly the same counting argument once the dependence between two witnesses is understood.

For fixed $x$ the expected number of successful witnesses is $r\nu/k$. Controlling its sum over rows would tell us little about how the successes are distributed over symbols. The next observation identifies the precise second moment we need.

\begin{lemma}[Greedy selection]\label{greedy}
Suppose $\E Z_a^2\le C\mu^2$ for every $a$. For $0<\delta<1$ there is a choice of the lists and of rows covering a set $U$ of new symbols with
\begin{equation}
     |U|\ge \delta^2 r/C,\qquad
     \#\{\text{chosen rows}\}\le\frac{|U|}{(1-\delta)k}. \label{greed}
\end{equation}
\end{lemma}
\begin{proof}
For a realized sample select a row whenever it covers at least $(1-\delta)k$ still uncovered symbols using the sampled lists. Stop when no such row remains. The selected rows meet the second inequality by construction. Each successful witness must then have at least $\delta k$ of its symbols in $U$, since otherwise its row could still be selected. Summing over witnesses gives
\[
     \delta\sum_a Z_a\le\sum_{a\in U} Z_a .
\]
By Cauchy--Schwarz over the sample and the symbol together,
\[
    \delta r\mu \le \E\sum_a {\bf1}_{a\in U} Z_a
       \le \left(\E |U|\cdot\sum_a\E Z_a^2\right)^{1/2}.
\]
The hypothesis gives $\E|U|\ge\delta^2r/C$, as required.
\end{proof}

The other sides together cost at most $db$. Thus the sampled lists are inexpensive per new symbol as long as $C$ is bounded and $b=o(r/k)$. The argument does not demand concentration simultaneously for all the symbols.

\subsection{An alternative when the rows overlap}
For $x,y\in\cX$ and $a,c\in\cA$ let $g_{xy}(a,c)=\PP_z(F(x,a,z)=F(y,c,z))$, with $z$ uniform on the product of intermediate sets. Write $G_{xy}=\sum_{a,c}g_{xy}(a,c)$. For fixed $x,y$, the matrix $g_{xy}$ has row and column sums at most one. Also $\sum_y g_{xy}(a,c)\le1$ for fixed $x,a,c$. Both assertions follow by fixing $z$ and using injectivity. In particular $G_{xy}\le r$.

For fixed $z$, define $J_x(z)=\{F(x,a,z):a\in\cA\}$. Injectivity in $a$ gives
\[
                  G_{xy}=\E_z |J_x(z)\cap J_y(z)|.
\]
The same intermediate tuple is used in both rows. This restriction is what will allow us to discard the intermediate lists when overlap is large.

\begin{lemma}[A common row]\label{pivot}
Suppose a row $x$ has at least $S$ other rows $y$ with $G_{xy}>H$. Give each non-row coordinate weight $W\ge1$. For every integer $1\le s\le SH/(2r)$ there is a box covering a positive number of new symbols at weighted cost per new symbol at most
\begin{equation}
               \frac4H\bigl(s+W(d-1+r/s)\bigr).
               \label{pivotcost}
\end{equation}
For $d=1$ any $1\le s\le S$ is allowed.
\end{lemma}
\begin{proof}
If there are $S$ such rows, fix them. By averaging choose one $z$ for which the sum of the $S$ intersection sizes is at least $SH$. At least $SH/(2r)$ of the rows then have intersection size at least $H/2$. Choose any $s$ of these, where $1\le s\le SH/(2r)$.
Indeed, rows below the cutoff contribute at most $SH/2$ in total and any one row contributes at most $r$. If $d=1$, there is no averaging over $z$ and every one of the $S$ rows qualifies.

Use those rows, the fixed intermediate coordinates, and a random subset of $J_x(z)$, retaining each last coordinate independently with probability $1/s$. If a symbol has $j$ incidences in the chosen rows inside $J_x(z)$, their last coordinates are distinct by injectivity in the row. Its chance of being covered is at least
\[
          1-(1-1/s)^j\ge 1-\e^{-j/s}\ge j/(2s)
          \qquad(0\le j\le s).
\]
There are at least $sH/2$ incidences. Summing the probabilities gives expected coverage at least $H/4$, while the expected cost is $s+W(d-1+r/s)$. For nonnegative costs some outcome of positive coverage has ratio at most the ratio of expectations. Otherwise multiplying by coverage and taking expectations gives a contradiction.
\end{proof}

It is useful to compare this step with dependent random choice~\cite[\S2]{fs}. In the incidence graph between rows and columns at fixed $z$, $|J_x(z)\cap J_y(z)|$ is a common-neighborhood size. The usual argument takes a random common neighborhood and seeks good intersections for all small subsets of it. Here the pivot and its neighbors have already been found. We sample inside the pivot's neighborhood and use the distinct columns for a given symbol to count how many \emph{different} symbols are covered.

Figure~\ref{pivotpic} illustrates the two effects of overlap. It makes a uniform sample less informative, but also tells us where to sample instead.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small]
\foreach \offset/\single in {0/0,6.7/1}{
\begin{scope}[xshift=\offset cm,x=.50cm,y=-.50cm]
\foreach \i in {0,...,7}{
\node[ink!75] at (\i,-1){\i};
\node[ink!75] at (-1,\i){\i};
\foreach \j in {0,...,7}{
\pgfmathtruncatemacro{\v}{mod(\i+\j,8)}
\pgfmathtruncatemacro{\markcell}{ifthenelse(mod(\v,2)==0,1,0)}
\ifnum\markcell=1
\ifnum\single=0
\fill[sea!15] (\i-.49,\j-.49) rectangle ++(.98,.98);
\node[sea] at (\i,\j){\v};
\else
\pgfmathtruncatemacro{\take}{ifthenelse(\i==0 && mod(\j,2)==0,1,0)}
\ifnum\take=1
\fill[sea] (\i-.49,\j-.49) rectangle ++(.98,.98);
\node[white] at (\i,\j){\v};
\fi\fi\fi}}
\foreach \i in {0,...,8}{\draw[ink!20,thin] (\i-.5,-.5)--++(0,8) (-.5,\i-.5)--++(8,0);}
\ifnum\single=0
\draw[rust,thick] (-.5,-.5) rectangle (7.5,.5);
\node at (3.5,8.35){All requested entries};
\else
\draw[sea,thick] (-.5,-.5) rectangle (.5,7.5);
\node at (3.5,8.35){One reusable column};
\fi
\end{scope}}
\end{tikzpicture}
\caption{Addition modulo eight with targets $0,2,4,6$. The even rows use precisely the same four columns as row zero, outlined on the left. In any one of those columns the four even rows display all four targets, each once.}\label{pivotpic}
\end{figure}

\section{The second moment for Latin tables}\label{latinmoment}
The usual second moment for a count of configurations is a sum over pairs, classified by their intersections (see Alon and Spencer~\cite[Ch.~4]{as}). Here the relevant intersection is between positions in random lists. Even after that intersection has been specified, two pairs of witnesses with the same pattern can have very different probabilities. A shared draw may enforce identical requirements, incompatible requirements, or two equations on other draws.

We compare their joint probability with $N^{-2k}$. Two tests sharing all positions can already increase this ratio by $N$. In that case the probability is governed by $g_{xy}$, so the preceding overlap test measures exactly the dangerous part of the dependence.

Put $\theta=(k-1)/(r-1)$, $\rho=b^d/N$, $B=b-k+1$, $\tau=N/B^d$, and $Q=N/\min_i|\cY_i|$. Define
\[
 D=\begin{cases}
 1 & d=1,\\
 (1+Q^2 N^{1/(2d)}/B)^{d k^2} & d\ge2,
 \end{cases}
 \qquad M=\min\{\exp(kr\rho),\,\exp(2\sqrt{kr\rho})\}.
\]
Here $\theta$ is the inclusion probability of an additional symbol, $\rho$ is the expected number of representations of one symbol in one row of the sample, and $B$ bounds from below the number of unused positions at any step of an injection.

\begin{proposition}[Marked second moment]\label{moment}
If each row has fewer than $S$ other rows with $G_{xy}>H$, then $\E Z_a^2\le C\mu^2$ for each $a$, with
\begin{equation}
 C=D\left[\e^{\tau\theta^2 H}
   \left(1+\frac rR(2\tau\theta+\tau^2\theta^2)\right)
             +\frac{(S+1)M}{\mu}\right].
 \label{momentbound}
\end{equation}
\end{proposition}
The factors $D$ and $M$ have different origins. Partial coincidences between tests cost $D$. Repeated rows require a separate estimate, with loss $M$ relative to the first moment. In particular $D=1$ for two factors, a fact used in Section~\ref{explicit}.

We will average in three stages. First fix the symbols and all positions and integrate the sampled values. Next average the coincidences of positions, still fixing the symbols. Finally average the symbols subject to including the specified one. Reversing the last two steps without keeping track of distinct endpoints would charge the same symbol more than once.

\subsection{Integrating the private draws}
Fix rows $x,y$ and two $k$-sets of symbols $U,V$. A test is one prescribed symbol in one of the two witnesses. Draw a bipartite multigraph on the tests with an edge of color $i$ whenever the two tests use the same position on axis $i$. Each color is a matching. Equality of the sampled \emph{values} at different positions creates no edge. A pair joined in all $d$ colors is a \emph{full pair}. It forms an entire component.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[every node/.style={font=\small},test/.style={circle,draw=ink,fill=white,inner sep=2.1pt,minimum size=6mm},a/.style={sea,very thick},b/.style={rust,thick,dashed}]
\draw[a] (0,1.65) to[bend right=30] (0,0);
\draw[b] (0,1.65) to[bend left=30] (0,0);
\node[test] at (0,1.65){$a$};\node[test] at (0,0){$c$};
\draw[a] (3,1.65)--(3,0) (4.8,1.65)--(4.8,0);
\draw[b] (3,0)--(4.8,1.65);
\draw[b] (3,1.65)--(2.25,1.65) (4.8,0)--(5.55,0);
\fill[rust] (2.25,1.65) circle(2pt) (5.55,0) circle(2pt);
\foreach \x/\y/\i in {3/1.65/1,3/0/2,4.8/1.65/3,4.8/0/4}{\node[test] at (\x,\y){\i};}
\draw[a] (7.5,1.65)--(7.5,0) (9.5,1.65)--(9.5,0);
\draw[b] (7.5,0)--(9.5,1.65) (7.5,1.65)--(9.5,0);
\foreach \x in {7.5,9.5}{\foreach \y in {0,1.65}{\node[test] at (\x,\y){};}}
\node at (0,-.7){Full pair};
\node at (3.9,-.7){Private draws};
\node at (8.5,-.7){Closed component};
\end{tikzpicture}
\caption{Two witnesses for $d=2$, one above the other. Solid and dashed edges encode the two axes. On the left both draws agree by position. In the middle, integrate the private draw at the left dot and then follow the numbered order. On the right there is no starting point until one test is dropped.}\label{graphpic}
\end{figure}

\begin{lemma}\label{components}
For fixed injections divide the joint success probability by $N^{-2k}$. A full pair on $a,c$ contributes exactly $Ng_{xy}(a,c)$. Isolated tests contribute one. All remaining components together contribute at most
\[
       (Q^2 N^{1/(2d)})^e ,
\]
where $e$ counts their edges with multiplicity.
\end{lemma}
\begin{proof}
Write $Y_{i,j}$ for the draw in slot $j$ of list $i$. Each test compares one last draw to a function of $d-1$ intermediate draws. On fixing all but one of its variables we have
\[
 \PP(\text{test succeeds}\mid\text{other variables})
 \le |\cY_i|^{-1}\le Q/N
\]
if the remaining variable is on axis $i$. This uses injectivity for $i<d$ and the fact that the output is prescribed for $i=d$. Each variable occurs at most once in each witness. Thus the graph records every variable occurring twice, and different components involve disjoint draws. The last coordinate of a full pair must hit a common output, which has probability $g_{xy}(a,c)/N$. An isolated test succeeds with probability $1/N$.

Suppose a remaining component on $v$ vertices has a private draw, meaning a position used by only one test. Integrate over that draw with all others fixed. The other indicators are constant in this integration. Separate injectivity leaves at most one successful value, of probability at most $Q/N$. More explicitly, for its indicator $I$, the product $H_0$ of the remaining indicators and the private variable $Y$,
\[
 \E(IH_0)=\E\bigl[H_0\,\E(I\mid\text{all draws except }Y)\bigr]
       \le (Q/N)\E H_0.
\]
Every draw shared with a neighbor now occurs in just that neighbor among the remaining tests. Proceed along a spanning tree starting at the deleted vertex, as in Figure~\ref{graphpic}. This is successive integration of an inequality. We have never conditioned the remaining tests on success of the deleted ones. The normalized contribution is at most $Q^v$.

If there is no private draw, drop one test by bounding its indicator by one. The same procedure now gives $NQ^{v-1}$ after normalization. Such a component is $d$-regular and bipartite, so its parts have equal size. Since a two-vertex component would be a full pair, $v\ge4$ and its $dv/2$ edges number at least $2d$. Thus the loss of $N$ can be paid at rate $N^{1/(2d)}$ per edge. In both cases the vertex count is at most twice the edge count. Multiplying over components proves the bound.
\end{proof}

\begin{remark}[Why a closed component costs an extra factor]
Consider the four-cycle in Figure~\ref{graphpic} for $d=2$. In a fixed row over $\mathbb Z/N\mathbb Z$ let a test for symbol $a$ require $Y=Z+a$. Take the four equations
\[
 Y_1=Z_1+a,\quad Y_2=Z_2+c,\quad
 Y_2=Z_1+c,\quad Y_1=Z_2+a \qquad (a\ne c).
\]
The first two form one witness and the last two form the other. Joint success is exactly $Z_1=Z_2$ together with the first two equations. It has probability $N^{-3}$, although four separate tests would cost $N^{-4}$. With $Q=1$ the component bound is attained. The extra factor $N$ is real even for an addition table.
\end{remark}

\subsection{Averaging the positions before the symbols}
We record the exact cost of sharing positions. This count will apply again to the last list in Section~\ref{weighted}. On one axis fix the first injection and let the second be uniform. A matching $M$ of size $j$ between the two sets of $k$ slots prescribes the entire intersection if its $j$ specified positions are used and all other positions of the second injection avoid the image of the first. Thus
\begin{equation}\label{exactmatch}
 \PP(\text{exact matching }M)
 =\frac{(b-k)_{k-j}}{(b)_k}
 \le\PP(\text{matching contains }M)
 =\frac1{(b)_j}\le B^{-j}.
\end{equation}
We take $(n)_0=1$ and $(n)_i=0$ for $i>n$. In particular, when $b<2k$ some intersections are forced. The bound applies without any assumption about independence of edges on a single axis.

We first average over the injections, keeping $U,V$ fixed. Write $\mathcal M(U,V)$ for the matchings between the two sets, including the empty matching. For a symbol occurring on both sides we keep two distinct vertices.
\begin{lemma}\label{matching}
For independent uniform injections in the two witnesses, the joint success probability divided by $N^{-2k}$ is at most
\begin{equation}\label{polynomial}
 D\sum_{M_0\in\mathcal M(U,V)}
          \prod_{(a,c)\in M_0}\tau g_{xy}(a,c).
\end{equation}
\end{lemma}
\begin{proof}
Hold the first injections fixed. Multiply \eqref{exactmatch} over the $d$ independently chosen second injections. Hence the probability of any \emph{exact} coincidence graph is at most $B^{-1}$ per edge, by ignoring the absence of other edges. This step concerns only positions. We can therefore estimate the tests on the sampled values for that exact graph by Lemma~\ref{components}.

First specify the matching $M_0$ of full pairs. If there are $e$ other edges, the bound for this one graph including its probability is
\[
 B^{-d|M_0|-e}
 \prod_{(a,c)\in M_0}\bigl(Ng_{xy}(a,c)\bigr)
 (Q^2N^{1/(2d)})^e
 =\prod_{(a,c)\in M_0}\bigl(\tau g_{xy}(a,c)\bigr)
 \left(\frac{Q^2 N^{1/(2d)}}B\right)^e .
\] On all remaining edges the combined factor per edge is at most $Q^2 N^{1/(2d)}/B$. Only now do we discard the compatibility conditions on those remaining edges. Summing over arbitrary subsets of at most $dk^2$ possible colored edges gives $D$ by the binomial theorem. For $d=1$ every edge is already full, so there is no remaining factor.
\end{proof}

\subsection{Ordinary pairs of rows}
Fix the distinguished symbol $a$ and choose $U,V$ independently and uniformly among $k$-sets containing it. Averaging the probability ratio of Lemma~\ref{matching} over these sets gives $\E(Z_{x,a}Z_{y,a})/\nu^2$ on the left. Indeed the number of possible witnesses through $a$ is $\nu N^k$ in each row.

To justify the endpoint charges, sum first over matchings on two labeled copies of the entire set of $r$ symbols. A matching occurs in the sum in \eqref{polynomial} precisely when all its left endpoints belong to $U$ and all its right endpoints to $V$. If $j_1,j_2$ are the respective numbers of endpoints other than $a$, this has probability
\[
 \frac{(k-1)_{j_1}}{(r-1)_{j_1}}
 \frac{(k-1)_{j_2}}{(r-1)_{j_2}}
 \le \theta^{j_1+j_2}.
\]
Indeed the two sets are independent even when some labels occur on both sides. On each side the endpoints are distinct by the matching condition. Each successive factor is at most $\theta$. Every edge away from both copies of $a$ then pays $\theta^2$. For $j$ such edges we can order them, sum freely over endpoints, and divide by $j!$. This relaxation is valid now that all inclusion charges have been paid. Their total contribution, summed over $j$, is at most
\[
 \sum_{j\ge0}\frac{(\tau\theta^2G_{xy})^j}{j!}
 =\exp(\tau\theta^2G_{xy}).
\]
Each of the two distinguished vertices avoids one inclusion charge. For $x\ne y$ they cannot be matched together since $g_{xy}(a,a)=0$ by row injectivity. Put
\[
 P_{xy}=\sum_{c\ne a} g_{xy}(a,c),\qquad T_{xy}=\sum_{c\ne a}g_{xy}(c,a).
\]
An edge incident to the first copy now costs at most $\tau\theta P_{xy}$ after summation, and the second costs at most $\tau\theta T_{xy}$. Allowing either edge to be absent gives, when $G_{xy}\le H$,
\[
 \frac{\E(Z_{x,a}Z_{y,a})}{\nu^2}
 \le D\e^{\tau\theta^2H}(1+\tau\theta P_{xy})(1+\tau\theta T_{xy}).
\]
The factors need not be small individually. For fixed $x$, however, $P_{xy},T_{xy}\le1$ and their sums over $y$ are each at most $r$. Thus $\sum_y P_{xy}T_{xy}\le r$ as well. Consequently, with the sum over ordered distinct ordinary pairs,
\[
 \frac{1}{R^2}\sum_{\rm ordinary}
 (1+\tau\theta P_{xy})(1+\tau\theta T_{xy})
 \le 1+\frac rR(2\tau\theta+\tau^2\theta^2).
\]
The factor $R^{-2}$ comes from $\nu^2/\mu^2$. This proves the first term of \eqref{momentbound}.

\subsection{The diagonal and exceptional pairs}
\begin{lemma}\label{diag}
For each $x,a$ one has $\E Z_{x,a}^2\le\nu DM$.
\end{lemma}
\begin{proof}
The ordinary-pair calculation loses too much here. In one row a shared test for the same symbol succeeds automatically once the first witness succeeds. We therefore count how many tests the second witness must replace.

Fix the first witness, including its injections, and let $E$ denote its success. Suppose that exactly $k-j$ tests form full pairs. In a fixed row, injectivity in the symbol forces both ends of each full pair to have the same label. Choose the $k-j$ shared labels among the first $k$ and choose the $j$ remaining labels from the $r-k+j$ still available. We may ignore the requirement to include $a$ for this upper bound. There are at most
\[
 \binom kj\binom{r-k+j}j\le\binom kj\binom rj
\]
choices. A label from the first witness can reappear without forming a full pair. The indices of the full pairs are forced, with no permutation factor since tests are labeled by their symbols.

Fix an exact pattern of $e$ further coincidences. It specifies $e$ distinct slots among the $dj$ still to be assigned, so there are at most $b^{dj-e}$ assignments. For each assignment with success event $E'$, Lemma~\ref{components} gives
\[
 \PP(E'\mid E)=\frac{\PP(E\cap E')}{N^{-k}}
 \le\frac{N^{-2k}N^{k-j}}{N^{-k}}(Q^2 N^{1/(2d)})^e .
\]
This division averages over the first draws conditional on success. Fixing their realized values as well could destroy the estimate.

Multiplying the two bounds leaves $\rho^j(Q^2N^{1/(2d)}/b)^e$. For $d\ge2$ the sum of the last factors over exact patterns is at most $(1+Q^2N^{1/(2d)}/b)^{dk^2}\le D$. For $d=1$ no further edge is possible. Thus the conditional expected number of second witnesses is at most $D\sum_j\binom kj\binom rj\rho^j$, including the identical witness at $j=0$. Weight by $\PP(E)$ and sum over the first witness to obtain
\[
 \E Z_{x,a}^2\le\nu D\sum_{j=0}^k\binom kj\binom rj\rho^j.
\]
Bounding the first binomial coefficient by $k^j$ gives $\exp(kr\rho)$ for the sum. Using $k^j/j!$ instead bounds it by $\sum_j(kr\rho)^j/(j!)^2\le\exp(2\sqrt{kr\rho})$.
\end{proof}
\begin{proof}[Conclusion of the proof of Proposition~\ref{moment}]
Cauchy--Schwarz and Lemma~\ref{diag} give the same upper bound $\nu DM$ for any pair of rows. Apply it to the at most $R(S+1)$ exceptional or diagonal ordered pairs. On division by $\mu^2$ they contribute at most $D(S+1)M/\mu$. Adding the ordinary pairs proves \eqref{momentbound}.
\end{proof}

\section{Attaining the counting bound}\label{asym}
\begin{proof}[Proof of Theorem~\ref{box}]
We have already proved the lower bounds in Lemma~\ref{lower}. The upper bound will pay for almost everything on the row axis. To make the other sides negligible, we charge them a large fixed weight and obtain the same leading estimate for the weighted cost.

Fix $0<\epsilon<1/4$ and give every non-row coordinate weight $W=1/\epsilon$. Continue while $m/L^2<r\le m$. At each step put
\begin{equation}
       w=\log\frac{N^{1/h}L}{r},\qquad
       b=\lfloor r/L\rfloor,\qquad
       k=\left\lfloor(1-\epsilon)\frac{d L}{h^2w}\right\rfloor .
       \label{parameters}
\end{equation}
Here $u\le w\le u+2\log L$, so $w\to\infty$, $w=o(L)$ and $k\to\infty$ uniformly. Both $b$ and $r$ are $N^{1/h+o(1)}$. Since $k/L\to0$, we pay only $o(r/k)$ for all the sampled lists together.

The denominator $hw$ measures the logarithmic cost of one more test. The available logarithmic budget is $\log(R/r)\sim dL/h$ because we want witnesses through a particular symbol. Taking $k$ a little below the quotient leaves room for the exceptional pairs.

\step{The supply of witnesses.}
We allow enough slack for the expected witness count per symbol to grow by a power of $N$. Using $\binom rk\ge(r/k)^k$ (compare factors) and $(b)_k\ge B^k$ in \eqref{mean} gives
\[
   \mu\ge \frac{Rk}{r}\left(\frac{rB^d}{kN}\right)^k,\qquad
   \log\frac{kN}{rB^d}=hw+\log(k/L)+o(1)\le hw .
\]
The first factor is $N^{d/h+o(1)}$ and the exponent spent on the second is at most $khw\le(1-\epsilon)dL/h$. Thus $\mu\ge N^{\epsilon d/h+o(1)}$. In addition,
\[
 r\rho\le L\e^{-hw},\qquad M\le\exp(2\sqrt{kr\rho})=N^{o(1)}.
\]
When $d\ge2$, $1/(2d)<1/h$ and $Q=N^{o(1)}$, hence $D=1+o(1)$. For $d=1$ it is one exactly. Set
\[
        S=\lceil N^{\epsilon/(2h)}\rceil,\qquad
        H=\frac1{L\tau\theta^2}=N^{1/h+o(1)}.
\]
If there are many large overlaps, take $s=\lfloor\sqrt S\rfloor$ in \eqref{pivotcost}. Indeed $SH/(2r)\ge s$ for large $N$, and \eqref{pivotcost} is $o(1/k)$ since $H=N^{1/h+o(1)}$ and $r/H=N^{o(1)}$.

Otherwise \eqref{momentbound} gives $C=1+o(1)$, since $\tau\theta^2 H=1/L$ and
\[
 \frac rR(2\tau\theta+\tau^2\theta^2)=N^{-d/h+o(1)},\qquad
 \frac{(S+1)M}{\mu}\le N^{-\epsilon(d-1/2)/h+o(1)}.
\]
Here $\tau=N^{1/h+o(1)}$ and $\tau\theta=N^{o(1)}$. Apply \eqref{greed} with $\delta=\epsilon$. We cover at least $\epsilon^2r/2$ symbols and pay weighted cost per covered symbol at most $1/((1-\epsilon)k)+o(1/k)$.

\step{Adding the costs.}
If $j$ symbols are covered at a step, charge them to the integers $r-j+1,\ldots,r$. Each of these integers $i$ satisfies $\log(N^{1/h}L/i)\ge w$. The total weighted cost, including $O_{\epsilon,h}(m/L^2)$ for the leftover symbols represented individually, is at most
\[
 \left(\frac{1}{(1-\epsilon)^2}+o(1)\right)
 \frac{h^2}{dL}\sum_{i=1}^m\log\frac{N^{1/h}L}{i}+O_{\epsilon,h}(m/L^2).
\]
The sum is at most $m(u+1)$ by integrating $\log t$ to bound $\log(m!)$ from below. Let $\epsilon$ tend to zero sufficiently slowly, using successive fixed values as $N$ grows. The weight $1/\epsilon$ makes the other sides negligible.
Taking the union of the sides gives the common-list upper bound. Together with the count for common lists this proves both sharpness statements.
\end{proof}

\begin{corollary}[Balanced sides]\label{balanced}
For any full Latin hypercube and target set satisfying \eqref{range}, there is a covering box whose largest side has size at most $(1+o(1))\val_h(N,m)/h$. The leading bound is sharp for a uniform target set with high probability.
\end{corollary}
\begin{proof}
We can choose which axis bears almost the entire cost. Partition the targets into $h$ classes of sizes differing by at most one and apply Theorem~\ref{box} once to each class, with a different row axis each time. For each class the parameter $u$ becomes $u+\log h+o(1)$, so the leading cost is $(1+o(1))\val_h(N,m)/h$. On taking unions each axis pays this cost once and only lower order terms for the remaining classes. The lower bound follows by summing the side lengths and applying Lemma~\ref{lower}.
\end{proof}

\section{Overlapping requests and unequal costs}\label{weighted}

A symbol in a Latin square specifies a permutation of the columns. Suppose we start instead with an arbitrary collection of permutations. We still want a rectangle meeting the graph of each one, but two permutations may agree almost everywhere. A single cell may even satisfy all the requests. This example suggests keeping the useful multiplicity of a cell while enforcing the Latin property only within each request.

\paragraph{Relation to set cover with pairs.}
For two axes take the disjoint union of the row and column alphabets as the objects. A pair $(x,y)$ covers $\{a:(x,y)\in E_a\}$, and a same-side pair covers nothing. With costs $1$ and $W_1$ this is precisely a bipartite instance of set cover with pairs in the sense of Hassin and Segev~\cite{hs}. Equivalently, put all these colors on edge $xy$ in the minimum weight multicolored subgraph formulation of Hajiaghayi et al.~\cite[\S1]{multi}. Those works study approximation relative to the optimum of the given instance. For example, the linear programming rounding in \cite[\S4]{multi} gives an $O(\sqrt f\log m)$ factor when the largest color class has $f$ edges. Our question is extremal. Under a spread condition on each color, what absolute cost suffices for \emph{every} instance, and when is that bound attained? Identical requests could all be satisfied by a single pair, so a sharp worst-case bound alone gives no comparable approximation ratio. For $h>2$ the edges are replaced by tuples with one entry from each axis.

\subsection{The covering theorem}
Use the axes of Theorem~\ref{box} and write $V=R|\cl Z|$. Each request $a$ specifies a nonempty set $E_a\subseteq\cX\times\cl Z\times\cY_d$. A box meets the request when it contains one member of $E_a$. The cost and parameters are
\[
 |X|+\sum_{i=1}^d W_i|Y_i|,\qquad
 L=\log N,\qquad J=\log\frac{NL^h\prod_i W_i}{m^h}.
\]
Recall that $1\le W_i=N^{o(1)}$, $J\to\infty$ and $J=o(L)$. In particular $m=N^{1/h+o(1)}$. For $0\le i\le d$ let $\pi_i$ delete axis $i$, numbering the row axis zero.

\begin{theorem}[Weighted covering]\label{weightedthm}
For each of $m$ requests let there be a probability distribution on $E_a$ such that two independent draws $\xi,\xi'$ from it satisfy, for every $i$,
\begin{equation}\label{collision}
 \PP(\pi_i\xi=\pi_i\xi')\le\Delta/V,\qquad
 \Delta\ge1,\qquad\log\Delta=o(J).
\end{equation}
There exists a box meeting all requests with cost at most
\begin{equation}\label{weightedprice}
 (1+o(1))\frac hd\,\frac{mJ}{L}.
\end{equation}
This is sharp in the worst case, even for disjoint requests on full axes. For fixed $h$ a deterministic algorithm attains this upper bound in polynomial time given the explicit relations and rational weights. The distributions need not be supplied.
\end{theorem}

The collision probability is the sum of squared masses of lines in one direction. A uniform distribution on a Latin fiber makes every projection injective on its support and gives $1/V$. Thus the theorem at unit weights gives the upper bound in Theorem~\ref{box}. To recover the small non-row sides, let all $W_i$ tend to infinity with $\log W_i=o(u)$. Then $J=hu+o(u)$. The lower bound in Lemma~\ref{lower} applies to distinct random fibers of any full Latin hypercube and proves the sharpness assertion.

\begin{corollary}\label{perms}
For any $\lfloor\sqrt N\rfloor$ permutations $\pi$ of $[N]$ there are $X,Y$ with $\pi(X)\cap Y\ne\varnothing$ for every one of them and
\[
 |X|+|Y|\le(4+o(1))\sqrt N\log\log N/\log N.
\]
The worst-case leading constant is $4$.
\end{corollary}
\begin{proof}
Use the uniform distribution on each graph. Distinct shifts $x\mapsto x+a$ on the cyclic group realize the Latin lower bound.
\end{proof}

A similar example allows an adversary to discard a fixed fraction of the representations of each requested group element, independently for different elements. If at least $cN$ representations remain per element for fixed $c>0$, the uniform law works with $\Delta=1/c$. More generally, a family of at least $cN^{h-1}$ words from $[N]^h$ with at most $C$ completions of any $h-1$ letters has each projected atom at most $C/(cN^{h-1})$. Thus many such families can be met by one box, regardless of their mutual intersections.

\subsection{Removing conflicts within a request}
We first replace each distribution by a large set of representatives. Only the existence of the distribution matters for this step.

\begin{lemma}\label{thin}
Within each $E_a$, every maximal subfamily having at most one point on each coordinate line has size at least $V/(h^2\Delta)$.
\end{lemma}
\begin{proof}
If $M_a$ points were kept, the lines through them in the $h$ directions cover $E_a$ by maximality. In each direction these lines have total mass at most $\sqrt{M_a\Delta/V}$ by Cauchy--Schwarz and \eqref{collision}. Summing over the directions gives the claim.
\end{proof}

Choose the subfamilies greedily. Each retained relation is the graph of a partial function $y=F_a(x,z)$, separately injective wherever defined. Different requests may still use the same tuple. Write $A=\lceil V/\min_a M_a\rceil\le\lceil h^2\Delta\rceil$.

In fact the hypothesis has an equivalent combinatorial form at this precision. Denote by $M_a^*$ the largest size of a subfamily of $E_a$ with at most one point per coordinate line. The lemma gives $V/M_a^*\le h^2\Delta$, while the uniform distribution on such a largest subfamily has collision probability $1/M_a^*$ in every projection. Thus the condition is exactly $\log(V/\min_a M_a^*)=o(J)$ for fixed $h$. For two factors these subfamilies are matchings. For higher arity any two of their tuples must differ in at least two coordinates. The greedy choice loses at most a fixed factor, which explains why no optimization oracle is needed.

\step{Grouping by multiplicity.}
Work with the current $r$ unserved requests. Set $W=\max_i W_i$ and continue while $m/(WL^2)<r\le m$. One cell carrying at least $hWL^2$ requests gives cost at most $1/L^2$ per request, so assume no such cell exists. Call the requests using a cell its marks. Here a cell is a full tuple, including its last coordinate. Group the nonempty cells by the number of marks in $[g,2g)$, $g=2^v$, $v\ge0$. Since there are at least $Vr/A$ incidences, some class carries at least $Vr/(2A(v+1)^2)$ incidences, by $\sum_{j\ge1}j^{-2}<2$.

Keep this class. Write $P=32A(v+1)^2$. Dividing its incidence count by $2g$ gives at least $8Vr/(gP)$ cells. Each now carries a set of $g$ to $2g-1$ marks, pairwise disjoint within a fixed $(x,z)$ as the last coordinate varies. Here $g,P=N^{o(1)}$ and $\log P\le o(J)+O(\log(v+1)+1)$.

The factor $(v+1)^2$ is useful when $J$ tends to infinity very slowly. Dividing equally among all multiplicity classes would introduce a logarithmic loss depending on their number even in the first class. The present loss depends only on the selected class, where a factor $g=2^v$ in the number of marks will compensate for it.

\subsection{Selecting the intermediate coordinates}\label{intermediate}
If two rows meet many of the same last columns, we would like to use Lemma~\ref{pivot}. Its proof required agreement at a \emph{common} intermediate tuple. An intersection after pooling several intermediate tuples may fail this test. Figure~\ref{indices} illustrates the distinction. We select the intermediate lists to limit such intersections simultaneously for all row pairs.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,x=1.12cm,y=.82cm]
\foreach \x/\lab in {0/{y_1},1/{y_2},2/{y_3},3/{y_4},4/{y_5},5/{y_6}}{
\node at (\x,2){$\lab$};
\draw[ink!40] (\x-.5,-.5) rectangle (\x+.5,1.5);
}
\draw[ink!40] (-.5,.5)--(5.5,.5);
\node at (-1,1){$x$};\node at (-1,0){$x'$};
\foreach \x in {0,3}{\fill[sea!14] (\x-.49,-.49) rectangle (\x+.49,1.49);}
\foreach \x in {2,5}{\fill[rust!12] (\x-.49,-.49) rectangle (\x+.49,1.49);}
\draw[ink!40] (-.5,.5)--(5.5,.5);
\foreach \x/\a/\b in {0/1/1,2/1/3,3/2/2,5/3/2}{
\node at (\x,1){$u_{\a}$};\node at (\x,0){$u_{\b}$};}
\node at (1,1){$u_3$};\node at (4,0){$u_1$};
\fill[sea!14] (6.25,.91) rectangle ++(.42,.42);
\fill[rust!12] (6.25,-.09) rectangle ++(.42,.42);
\node[anchor=west] at (6.83,1.1){Same indices};
\node[anchor=west] at (6.83,.1){Different indices};
\end{tikzpicture}
\caption{Each occupied site records the intermediate index tuple used to reach its column. Columns $y_1,y_4$ supply intersections with a fixed tuple. Columns $y_3,y_6$ count toward the error even if different indices happen to give equal values.}\label{indices}
\end{figure}

Set $b_i=\lfloor r/(LW_iP^4)\rfloor$. For each $i<d$ sample $b_i$ entries independently and uniformly, allowing repetition. Put
\[
       \ell=\prod_{i<d}b_i,\qquad T=r\ell=N^{1-1/h+o(1)}.
\]
Each index tuple $u$ specifies an intermediate tuple $z_u$. In a row call $(u,y)$ a site when $(x,z_u,y)$ is a retained cell. An index tuple is uniform in value on $\cl Z$, although two tuples can be dependent. By linearity, the expected total number of sites is at least
\[
 \frac{\ell}{|\cl Z|}\,\frac{8Vr}{gP}=\frac{8RT}{gP}.
\]
Sites count positions. If two index tuples give the same value, they still produce two sites at an occupied column. We remove this multiplicity before sampling last columns.

The factor $P^4$ in the list lengths leaves room to pay for the lists if only a fraction of order $P^{-2}$ of the requests is served. Any fixed power sufficiently larger than two would give the same leading constant.

\begin{lemma}\label{grid}
Put $U_0=T/\lceil N^{1/(4h)}\rceil$. There are intermediate lists from which one can retain at least $4RT/(gP)$ sites, with at most one site per row and last column. For any pair of different rows at most $(d-1)U_0$ common columns use different intermediate index tuples.
\end{lemma}
\begin{proof}
When $d=1$ the claim follows from the cell count. Otherwise we will penalize two kinds of collisions. Within rows it suffices to control the sum. Between rows we need a bound for each pair, so we use a fixed higher moment.

Let $C$ count ordered collisions within one row, summed over rows, between sites of different index tuples with the same last coordinate. Write $Q=N/\min_i|\cl Y_i|=N^{o(1)}$. For distinct tuples $u,u'$ choose a differing axis. Conditional on all draws off that axis, the two draws in it are independent. Choose a mark at each endpoint, allowing the same mark at both. For fixed other coordinates, exposing the first draw either leaves its output undefined or specifies a last column. The second draw has at most one value giving that column for its mark. This bounds the probability of two defined equal outputs by $Q/N$, without conditioning on their being defined. There are at most $\ell^2 r^2=T^2$ choices of indices and marks per row. Overcounting collisions at multiply marked cells only increases the bound. Thus
\[
           \E C\le R T^2 Q/N=o(RT/(gP)).
\]

For distinct rows $x,x'$ and $i<d$ let $D_{xx'i}$ count ordered lists of $a=8h$ collisions of sites across those rows, requiring all $2a$ indices on axis $i$ distinct. Conditional on the other axes, we can bound using two prescribed marks per collision. Hence
\[
   \E D_{xx'i}\le (T^2 Q/N)^a.
\]
Here the count is over ordered lists of collisions, not lists of their possible marks. For an upper bound one can designate a mark at each endpoint. The choices of indices and two marks for each collision number at most $(\ell^2r^2)^a$. With the other axes fixed, the $2a$ distinct indices leave independent draws. For each pair, fixing the first draw leaves at most one successful second value. This explains the exponent $a$ even if the collisions share indices on other axes.

Let $Z$ count all sites. Choose an outcome at least as good as the expectation of
\begin{equation}
       Z-C-RT\sum_{x\ne x',\,i<d}\frac{D_{xx'i}}{(U_0/2)^a}.       \label{iscore}
\end{equation}
To see the scale, use $T=N^{1-1/h+o(1)}$ and $a=8h$. The expected sum of fractions is at most
\[
 dN^2\left(\frac{2T^2Q}{NU_0}\right)^a
 \le dN^2\left(\frac{4TQ N^{1/(4h)}}N\right)^a
 = N^{2-3a/(4h)+o(1)}=N^{-4+o(1)} .
\]
Since $gP=N^{o(1)}$, both expected penalties are $o(RT/(gP))$. The chosen score therefore exceeds $4RT/(gP)$ for large $N$. Since $Z\le RT$, every one of the fractions is less than one.

Delete all but one site per row and last coordinate, at a loss of at most $C$. Suppose more than $U_0$ common columns between two rows use different indices on axis $i$. Each particular index on that axis occurs at most $T/b_i$ times in each row. In selecting the next collision, the indices of previous choices therefore exclude at most $4aT/b_i=o(U_0)$ candidates. For large $N$ this gives at least $(U_0/2)^a$ ordered lists, a contradiction. Summing over $i$ proves the result.
\end{proof}

Retain rows with at least $T_0=\lfloor T/(gP)\rfloor$ sites, and trim each to exactly $T_0$. To check their number $R_0$, count sites before this last trimming. The discarded rows contribute at most $RT_0$ and the retained ones at most $R_0T$, since at a fixed index tuple each of the $r$ marks determines at most one column. Hence $4RT/(gP)\le RT_0+R_0T$ and in particular $R_0\ge R/(gP)$. Write $I_x$ for these last columns and $I_{x,c}$ for those carrying mark $c$. Then
\begin{equation}
   |I_{x,c}|\le\ell,\qquad
   \#\{x:y\in I_{x,c}\}\le\ell,\qquad
   \#\{x:y\in I_x\}\le r\ell .                                \label{degree}
\end{equation}
For the first bound fix the row and mark and sum over the $\ell$ possible index tuples. For the second, at fixed $u,c,y$ there is at most one row by injectivity for mark $c$. Sum the second bound over marks for the third. From now on each occupied column of a row has exactly one retained index tuple, but it keeps all the marks of its cell.

\subsection{Using intersections at a common tuple}
Let $b=b_d$. The choice of $k$ is again governed by a first moment. The row size $T_0$ now includes the losses from multiplicity and thinning. It is convenient to include these losses in the logarithm
\[
 w=J+h\log(m/r)+\log g+(4d+1)\log P.
\]
The mean number of hits in one row is
\[
 \frac{bT_0}{N}\sim\frac{r\prod_{i=1}^d b_i}{NgP}
 \sim\frac{r^h}{NL^d\Pi gP^{4d+1}}=L\e^{-w}.
\]
All floors here have relative error $o(1)$ since each $b_i=N^{1/h+o(1)}$ and $T_0=N^{d/h+o(1)}$. Fix $0<\epsilon<1/4$ and take
\[
 k=\left\lfloor\frac{(1-\epsilon)dL}{hw}\right\rfloor .
\]
Uniformly in the current range, $w\to\infty$, $w=o(L)$ and $k\to\infty$. Write $\gamma=\epsilon/(20h)$ and $S=\lceil N^{\epsilon/(2h)}\rceil$. Call two distinct rows exceptional if $|I_x\cap I_{x'}|>T_0 N^{-\gamma}$.

Suppose one pivot has at least $S$ exceptional neighbors. Count coincidences using the same index tuple on both sides. By Lemma~\ref{grid} we lose at most $(d-1)U_0$ per neighbor, and
\[
 \frac{(d-1)U_0}{T_0N^{-\gamma}}\le
 N^{-1/(4h)+\gamma+o(1)}=o(1).
\]
Thus at least $T_0N^{-\gamma}/2$ coincidences per neighbor survive. Assign each to its unique common index tuple. Some tuple accounts for at least
\[
 \frac{ST_0 N^{-\gamma}}{2\ell}\sim
 \frac{SrN^{-\gamma}}{2gP}>SH,\qquad H=rN^{-2\gamma},
\]
since $gP=N^{o(1)}$. Return to the original cells of the chosen multiplicity class at the value of this tuple. All the counted columns occur there, even if other columns were lost in trimming. Each intersection has size at most $r$. Hence at least $SH/(2r)$ neighbors have intersection at least $H/2$.

Take $s=\lfloor\sqrt S\rfloor$ such neighbors, possible since $SH/(2r)\ge s$ for large $N$. At the fixed intermediate tuple, sample each occupied pivot column independently with probability $1/s$. A mark seen in $j$ chosen rows inside the intersection uses $j$ distinct columns by injectivity in the row. Its coverage probability is at least $1-\exp(-j/s)\ge j/(2s)$. Summed over marks, $j$ counts at least one incidence per column of each intersection, hence at least $sH/2$ incidences. Thus expected coverage is at least $H/4$. Some choice of positive coverage has cost per new mark at most
\begin{equation}\label{wpivot}
 4\bigl(s+W(d-1+r/s)\bigr)/H
 \le N^{-3\epsilon/(20h)+o(1)}=o(J/L).
\end{equation}
For this estimate use $s=N^{\epsilon/(4h)+o(1)}$ and $H=rN^{-\epsilon/(10h)}$. The term $Wr/(sH)$ gives the displayed exponent and both other terms are smaller. The bound is uniform even when $\log g$ is much larger than $J$. Discard the preliminary lists in this case.

\subsection{Sampling the last columns}
Assume each row has fewer than $S$ exceptional neighbors. Draw $b$ independent uniform last columns. A witness is a row and a $k$-subset of sample positions all hitting $I_x$. For a mark $c$ count a successful set once for \emph{each} of its positions carrying $c$. More explicitly, if the last draws are $Y_1,\ldots,Y_b$, set
\[
 Z_{x,c}=\sum_{\substack{D\subseteq[b]\\|D|=k}}
 \sum_{i\in D}{\bf1}_{Y_i\in I_{x,c}}
     \prod_{j\in D\setminus\{i\}}{\bf1}_{Y_j\in I_x},
 \qquad Z_c=\sum_x Z_{x,c}.
\]
For example, if $n_x$ positions hit $I_x$ and $n_{x,c}$ of them hit $I_{x,c}$, then
\[
 Z_{x,c}=n_{x,c}\binom{n_x-1}{k-1}\quad(n_x\ge1),
\]
with zero count when $n_x=0$. Choosing the distinguished occurrence first explains why a repeated column still counts at each of its positions. This multiplicity lets us count pairs by their shared positions. We will control repeated marks \emph{within} a witness separately. Define
\[
 p=T_0/N,\qquad \sigma=T_0/\ell,\qquad
 \nu_*=k\binom bk p^k/\sigma,\qquad \mu_*=R_0\nu_*.
\]
Unlike the actual means in Section~\ref{latinmoment}, the starred quantities are upper bounds common to every mark. Indeed
\[
 \E Z_{x,c}= k\binom bk \frac{|I_{x,c}|}{N}p^{k-1}
       =\nu_*\,\frac{|I_{x,c}|}{\ell}\le\nu_* .
\]
Since $\sigma\sim r/(gP)$, $R_0=N^{1+o(1)}$ and $\binom bk\ge(b/k)^k$,
\[
 \mu_*\ge\frac{R_0 k}{\sigma}\left(\frac{bp}{k}\right)^k
 \ge N^{d/h+o(1)}\exp(-kw)\ge N^{\epsilon d/h+o(1)}.
\]
For the middle inequality use
\[
          \log(k/(bp))=w+\log(k/L)+o(1)\le w.
\]
An individual mark may have disappeared altogether in the class selection. Thus even a small second moment on the scale $\mu_*^2$ cannot by itself give a positive probability of seeing that mark. The lower bound in the next subsection will be for all marks together.

\begin{lemma}[Marked witnesses on one axis]\label{marked}
If every row has fewer than $S$ exceptional neighbors, then for each mark $c$,
\[
 \E Z_c^2\le(1+o(1))\mu_*^2.
\]
\end{lemma}
\begin{proof}
\step{Normalization and the exact overlap law.}
Put $B=b-k+1$ and $\tau=N/(BT_0)=N^{o(1)}$. For distinct ordinary rows $x,y$ we compare the joint moment with $\nu_*^2$. Choose two independent uniform injections of $k$ labeled slots into $[b]$, the first slot on each side distinguished. Let $E_x,E_y$ require that the distinguished slot hit the columns carrying $c$ in its row and the others hit any occupied columns there. Each distinguished $k$-set has exactly $(k-1)!$ orderings, so
\begin{equation}\label{reference}
 \frac{\E(Z_{x,c}Z_{y,c})}{\nu_*^2}
 =\frac{\PP(E_x\cap E_y)}
 {[(\ell/N)p^{k-1}]^2}.
\end{equation}
The probability averages over the two injections and the same list of $b$ draws. The denominator is positive even when a row has no occurrence of $c$.

The shared positions form a matching $M$. Given this exact matching, each unpaired slot uses an independent uniform draw, and each matched pair uses one uniform draw independent of all other pairs and unpaired slots. These assertions hold because the matching refers only to indices. For a slot $i$ on the first side let $S_i$ be its required set and $a_i$ its reference size, either $(I_{x,c},\ell)$ or $(I_x,T_0)$. Define $S'_j,a'_j$ on the other side in the same way. The conditional numerator in \eqref{reference} is exactly
\[
 \prod_{i\text{ unpaired}}\frac{|S_i|}N
 \prod_{j\text{ unpaired}}\frac{|S'_j|}N
 \prod_{ij\in M}\frac{|S_i\cap S'_j|}N .
\]
After division, unpaired slots contribute at most one. By \eqref{exactmatch} the probability of $M$ is at most $B^{-|M|}$. Thus \eqref{reference} is bounded by
\begin{equation}\label{markedmatching}
 \sum_M\prod_{ij\in M}
       \frac{N|S_i\cap S'_j|}{B a_i a'_j}.
\end{equation}

\step{The two distinguished slots.}
The four possible weights are
\[
\begin{array}{c|c|c}
  &\text{ordinary at }y&\text{distinguished at }y \\ \hline
\text{ordinary at }x&
   \tau |I_x\cap I_y|/T_0 &
   C_{xy}=\tau |I_x\cap I_{y,c}|/\ell \\[2pt]
\text{distinguished at }x&
   A_{xy}=\tau |I_{x,c}\cap I_y|/\ell&
   F_{xy}=N|I_{x,c}\cap I_{y,c}|/(B\ell^2)
\end{array}
\]

For instance, two distinguished slots at a common position require a sample in $I_{x,c}\cap I_{y,c}$. Dividing its probability by $(\ell/N)^2$ and paying $1/B$ gives $F_{xy}$. In the original Latin calculation the two distinguished tests could not form a full pair in distinct rows. Pooling intermediate tuples has removed that conclusion. For example, in $F(x,c,z)=x+c+z$ modulo $N$, the mark $c$ in row $0$ at $z=1$ and in row $1$ at $z=0$ uses the same last column $c+1$. The term $F_{xy}$ accounts for precisely such coincidences.

First fix all edges incident to a distinguished slot. On the remaining ordinary slots we may sum over arbitrary subsets of possible edges. The factor is at most
\[
 (1+\tau N^{-\gamma})^{k^2}\le\exp(k^2\tau N^{-\gamma})=1+o(1).
\]
If the distinguished slots meet, they contribute $F_{xy}$ and no other edge can touch either. Otherwise each has at most $k-1$ ordinary partners or can be left unmatched. This is where retaining the matching constraint on these two slots matters. Thus
\[
 \frac{\E[Z_{x,c}Z_{y,c}]}{\nu_*^2}
 \le (1+o(1))\bigl[F_{xy}+(1+k A_{xy})(1+k C_{xy})\bigr].
\]
Both $A_{xy},C_{xy}\le\tau$. For fixed $x$, \eqref{degree} gives
\[
       \sum_y A_{xy}\le\tau r\ell,\quad
       \sum_y C_{xy}\le\tau T_0,\quad
       \sum_y F_{xy}\le N/B.
\]
To verify the first estimate, sum over the at most $\ell$ columns of $I_{x,c}$, each used in at most $r\ell$ rows. For the second use the $T_0$ columns of $I_x$, each bearing $c$ in at most $\ell$ rows. For the last use
\[
 \sum_y|I_{x,c}\cap I_{y,c}|\le |I_{x,c}|\ell\le\ell^2.
\]
Here $r\ell,T_0,N/B$ are all $N^{1-1/h+o(1)}$, whereas $R_0=N^{1+o(1)}$. The product term requires only $\sum_y A_{xy}C_{xy}\le\tau\sum_y C_{xy}$. Therefore for each $x$,
\[
 \frac1{R_0}\sum_y(F_{xy}+k A_{xy}+k C_{xy}+k^2 A_{xy}C_{xy})
 \le\frac{N/B+k\tau r\ell+(k+k^2\tau)\tau T_0}{R_0}
 =N^{-1/h+o(1)} .
\]
We extended only nonnegative error terms to all $y$. Summing the ordinary-pair bound and using $R_0^2\nu_*^2=\mu_*^2$ now gives at most $(1+o(1))\mu_*^2$.

\step{Repeated and exceptional rows.}
Work first in a single row, the case $I_{x,c}=\varnothing$ being immediate. Given a fixed successful distinguished witness, a second $k$-set with $k-j$ positions in common has $\binom kj\binom{b-k}j$ choices. Each fresh position must hit $I_x$, independently of the conditioned event. There are at most $k$ choices for the new distinguished slot. Ignoring the extra requirement that this slot bear $c$ leaves the upper bound $p^j$ for each choice, also when $j=0$. Summing over first witnesses with their success probabilities gives
\[
   \E Z_{x,c}^2\le\nu_* k\sum_{j=0}^k\binom kj\binom bj p^j
       \le\nu_* k\exp(2\sqrt{kbp}).
\]
The last inequality follows by comparing the series with the square of $\exp(\sqrt{kbp})$. Since $bp\sim L\exp(-w)$, the exponential is $N^{o(1)}$. The same bound for a row pair follows by Cauchy--Schwarz. At most $R_0(S+1)$ ordered pairs remain. After division by $\mu_*^2$ their contribution is at most
\[
 \frac{R_0(S+1)\nu_* k\exp(2\sqrt{kbp})}{\mu_*^2}
 \le N^{-\epsilon(d-1/2)/h+o(1)}=o(1).
\] This proves the claimed moment estimate.
\end{proof}

\subsection{Counting different marks}
A successful $k$-set of positions can carry many marks and still repeat the same ones. Call it good when its $k$ mark sets are pairwise disjoint. Testing this condition directly would make the algorithm difficult. Instead for each successful witness $D_0$ in a row let $p(D_0)$ count the unordered pairs of its slots whose mark sets intersect. Count a pair just once, however many marks it shares. Put
\[
 J'=gk\sum_{D_0}(1-p(D_0)),\qquad K=\sum_c Z_c^2,\qquad
 A'=\E J',\quad C'=\E K.
\]
The first quantity is at most $gk$ times the number of good witnesses. It can be negative, but its expectation is large. Conditional on a fixed witness succeeding, the column in each slot is independent and uniform on $I_x$. The first of two slots bears fewer than $2g$ marks and each can occur at most $\ell$ times in the row. Hence the probability of sharing a mark is at most $2g/\sigma$. The union used here has at most $2g\ell$ columns, including the first drawn column itself. By linearity the conditional mean of $p(D_0)$ is at most $\binom k2\,2g/\sigma=o(1)$ since $\sigma=N^{1/h+o(1)}$. No independence among the bad pairs is needed. Summing over $R_0\binom bk$ possible witnesses, each successful with probability $p^k$, and applying Lemma~\ref{marked} gives
\[
 A'\ge(1-o(1))gkR_0\binom bk p^k=(1-o(1))g\sigma\mu_*,
 \qquad C'\le(1+o(1))r\mu_*^2.
\]

The identity $g\sigma\mu_*=gk R_0\binom bk p^k$ explains the normalization. Although individual means may vanish, the total contribution from good witnesses has size at least $(1-o(1))(r/P)\mu_*$ in expectation.

We want $J'$ large relative to $\sqrt K$. A linear combination lets us impose this ratio before doing any greedy selection. Choose an outcome with
\begin{equation}\label{score}
 2C'J'-A'K\ge A'C',
\end{equation}
which is possible by averaging. Here $A',C'>0$. Thus $J'>0$, and with $t=J'/A'$ we have $K/C'\le2t-1\le t^2$.

Take rows greedily while one covers at least $(1-\epsilon)gk$ unserved marks. At termination every good witness contains at least $\epsilon gk$ served marks since its $k$ sets of marks are disjoint. Each of these marks contributes to $Z_c$ via its unique position in that good witness. More precisely, $\sum_{c\in U}Z_c$ counts triples consisting of a witness, one of its positions, and a served mark at that position. Several marks can share a position. Their triples are distinct because the last coordinate of the triple records the mark. A bad witness contributes nonpositively to $J'$ and nonnegatively to the counts. Thus, for the set $U$ newly served,
\[
   \epsilon J'\le\sum_{c\in U}Z_c\le\sqrt{|U|K},
   \qquad |U|\ge\epsilon^2(A')^2/C'\gg_\epsilon r/P^2 .
\]
Indeed $J'>0$ implies there is a good witness, so $K>0$, and $(J')^2/K\ge(A')^2/C'$. Finally $(g\sigma)^2/r\sim r/P^2$. Rows cost at most $1/((1-\epsilon)gk)$ per mark. The lists cost at most $dr/(LP^4)$ in total, hence $O_{h,\epsilon}(1/(LP^2))=o(J/L)$ per mark.

\begin{proof}[Conclusion of the existence proof of Theorem~\ref{weightedthm}]
If the pivot construction applies we do not need the preceding random last list. In every other class that survives the single-cell test, the factor $g$ in the greedy threshold pays for the extra $\log g$ in $w$. Indeed $\log A=o(J)$ and $(1+v)/2^v$ is bounded, so
\[
 \frac wg\le J+h\log(m/r)+o(J).
\]
In detail, $(\log g+(4d+1)\log P)/g$ is bounded by $O_h(1+\log A)$ uniformly in $v$. This is $o(J)$ even if $v\gg J$. Using the floor in $k$ costs a relative $o(1)$ uniformly. Including \eqref{wpivot} and the single-cell case, the cost per new request in every branch is at most
\[
    \left((1-\epsilon)^{-2}+o(1)\right)
    \frac{h}{dL}\bigl(J+h\log(m/r)\bigr).
\]
When a step serves $j$ marks, assign them the indices $i=r-j+1,\ldots,r$. Replacing $r$ by $i$ only increases the displayed bound. Each index is used at most once, so the sum of its logarithmic factors is at most
\[
 \sum_{i=1}^m \bigl(J+h\log(m/i)\bigr)\le m(J+h)=(1+o(1))mJ,
\]
where the inequality follows by integrating $\log(m/t)$ from $0$ to $m$. The final requests cost at most $hm/L^2$ by individual tuples. Letting $\epsilon$ decrease after taking the upper limit proves \eqref{weightedprice}.
\end{proof}

\subsection{Prescribed list sizes}\label{budgets}
The weights allow us to ask how many rows are needed if each other list has a prescribed capacity. It is tempting to assign a price inversely proportional to the capacity. We also need to keep the logarithm of the price product small, since that product enters the leading term.

\begin{corollary}\label{budget}
Let $m=N^{1/h+o(1)}$ and let $t_1,\ldots,t_d$ be positive integers. Suppose
\[
 \lambda=\log\frac{NL}{m\prod_i t_i}\longrightarrow\infty,\qquad
 \lambda=o(L),\qquad \sum_i t_i=o(m\lambda/L).
\]
With the same axes as in Theorem~\ref{weightedthm}, assume \eqref{collision} with $\log\Delta=o(\lambda)$. All requests can be met with
\[
 |Y_i|\le t_i\quad(1\le i\le d),\qquad
 |X|\le\left(\frac hd+o(1)\right)\frac{m\lambda}{L}.
\]
For every full Latin hypercube this row bound is sharp both in the worst case and with high probability for a uniform $m$-set of symbols.
\end{corollary}
\begin{proof}
Each $t_i$ is at most $N^{1/h+o(1)}$ and their product is $N^{d/h+o(1)}$, so each is $N^{1/h+o(1)}$. Set
\[
 W_i=\frac{m\lambda^2}{Lt_i}.
\]
These weights eventually exceed one and are $N^{o(1)}$. Substitution in \eqref{Jdef} gives $J=\lambda+2d\log\lambda$. Thus the extra factor $\lambda$ in each price affects the leading cost by a relative $o(1)$, while it forces $|Y_i|=O_h(t_i/\lambda)$ by \eqref{weightedprice}. The row bound follows since rows have unit cost.

Conversely, fix $0<\epsilon<1$ and allow only $q=\lfloor(1-\epsilon)hm\lambda/(dL)\rfloor$ rows. We count lists as in Lemma~\ref{lower}, now with at most $q+\sum_i t_i=(1+o(1))q$ tagged entries. The logarithm of the number of choices is at most $(d/h+o(1))qL$. For any choice the fraction of visible symbols is at most
\[
     \frac{q\prod_i t_i}{N}=\frac{qL}{m}\e^{-\lambda}.
\]
Its logarithm is at most $-\lambda+\log\lambda+O_h(1)$. The probability that some choice suffices is therefore at most $\exp((-\epsilon+o(1))m\lambda)$.
\end{proof}

For example, in a Latin square take $m=\lfloor\sqrt N\rfloor$ and allow $\lfloor\sqrt N/L^a\rfloor$ columns for fixed $a\ge1$. Then $\lambda=(1+a)\log L+o(1)$. The worst-case row count is
\[
 (2(1+a)+o(1))\sqrt N\,\frac{\log L}{L}.
\]
At $a=1$ the column list already costs a vanishing fraction of the total, yet the constant is still $4$. Saving another fixed power of $\log N$ on the columns increases the leading row cost.

\section{Deterministic construction}\label{algorithm}

We use the method of conditional probabilities (Alon and Spencer~\cite[\S16.1]{as}). Raghavan~\cite{rag} developed the use of efficiently computable estimators in deterministic rounding for packing problems. Here we can compute the conditional expectations of the scores themselves. In particular, the pair penalty in Section~\ref{weighted} lets us avoid computing the probability of no repeated mark. The random lists can be chosen one entry at a time. Two points require care. First, $k$ grows with $N$, so enumerating all witnesses would not be a polynomial-time procedure. Second, the proof chose parameters from asymptotic inequalities. The algorithm must find good parameters without knowing how fast the error terms tend to zero.

\begin{proof}[Proof of the algorithmic assertion of Theorem~\ref{weightedthm}]
Use the given order of the input to break ties. Greedily select the subfamilies of Lemma~\ref{thin} and compute $A$ from their sizes. No probability law or estimate of $\Delta$ enters this computation. At each later stage recompute the multiplicities using the remaining marks.

\step{Intermediate lists.}
For each candidate class and list lengths, use the score \eqref{iscore}. Each summand in $Z,C$ or $D_{xx'i}$ depends on at most $2a(d-1)$ entries of the intermediate lists, where $a=8h$. For instance, to test an ordered list of $a$ collisions, enumerate its pairs of index tuples and last columns and check whether the corresponding cells exist. A cell with several marks is counted once. Conditional on the entries already fixed, enumerate values of the remaining distinct entries in that term. Averaging and summing gives the exact conditional expectation. At each step choose an entry whose conditional expectation is at least the current one. This is polynomial for fixed $h$. The ceiling in $U_0$ can be evaluated by integer root extraction.

\step{Last columns.}
For a sample position $j$ the conditional distribution is either a point mass or uniform on the last alphabet. Write $p_j$ for its conditional probability of lying in $I_x$ for the current row. The expected count of successful $k$-sets in that row is
\[
 [t^k]\prod_{j=1}^b(1+t p_j).
\]
For the penalty in $J'$, fix a pair $i<j$. Enumerate its two column values to compute the probability that both are hits and their sets of marks intersect. Multiply by $[t^{k-2}]\prod_{\ell'\ne i,j}(1+t p_{\ell'})$. Summing over pairs and rows counts the expected penalty with precisely the required multiplicity.

For $K$ fix an ordered row pair $x,y$ and a mark $c$. At each position write $\mathbf1_I$ for the indicator that the draw there belongs to $I$. Take the conditional expectation of
\[
 (1+t\mathbf1_{I_x}+tu\mathbf1_{I_{x,c}})
 (1+v\mathbf1_{I_y}+vz\mathbf1_{I_{y,c}}).
\]
Multiply these expectations across positions and extract $[t^k v^k u z]$. The powers of $t,v$ require $k$ hits in each row, and $u,z$ select exactly one distinguished position on each side. The expectation is taken \emph{after} multiplying the two local factors because they test the same column. In particular the term in $tvuz$ counts the case represented by $F_{xy}$ in Lemma~\ref{marked}. Summing over the ordered row pairs and marks gives the conditional expectation of $K$.

Compute $A',C'$ once before fixing the last list. Keep them fixed as coefficients and choose each column to preserve or increase the conditional expectation of $2C'J'-A'K$. This gives \eqref{score}.

\step{Direct use of a pivot.}
For each intermediate tuple and pivot, form the intersections in the chosen class. For each $s$ try the $s$ other rows with largest intersections. This can only improve the lower bound on their total size. Independently retain pivot columns with probability $1/s$. For a mark, list the distinct columns in which one of the selected rows bears it. The probability of missing it is the product of their exclusion probabilities. Thus the conditional expected coverage and cost are computable. Discard trials with zero expected coverage. For a positive denominator one can fix each decision without increasing the ratio of expectations. Indeed, otherwise the two branches, weighted by their probabilities, would contradict the current ratio. A branch with zero coverage has nonnegative cost and can be ignored.

\step{Selecting the parameters.}
Try each nonempty multiplicity class, every $1\le b_i\le r$, every $2\le k\le\min(b_d,r)$ and every integer greedy threshold from $1$ to $2gk$. Use the deletion and trimming of Section~\ref{intermediate} for the sampled branch. Skip trials with zero trimming size, no rows or nonpositive $A'$ or $C'$. Include all the pivot trials and every single occupied cell as alternatives. For each candidate count the marks actually served and the actual weighted cost, discarding candidates with no new marks. Choose the least cost per new mark and remove those served.

For each fixed $\epsilon$ the choices analyzed in the proof are among these trials for large $N$, including the ceiling of $(1-\epsilon)gk$. The ratio is therefore at most the bound proved for the current $r$, irrespective of which requests were served earlier. In the final range individual cells suffice. This proves the same summation bound for one algorithm, simultaneously for every fixed $\epsilon$.

\step{Running time.}
All alphabets and allowed tuples may be listed explicitly. If only their sizes and the tuples are given, use individual representatives when $N>m^{2h}$, a case that eventually never occurs in the stated regime. Otherwise $N$ is polynomial in the input length. The number of trials per stage is polynomial for fixed $h$ and there are at most $m$ stages. Truncate each polynomial product at the required degrees. The number of monomials is polynomial, and common denominators divide products of alphabet sizes raised to the numbers of draws, or powers of $s$ for the pivot trials. Counts are bounded by products of polynomially many index and value choices. They, and sums of the input rational costs, have polynomial bit length. This is an algorithm for explicit tables. It need not be efficient in $\log N$.
\end{proof}

For the small-side assertion of Theorem~\ref{box} one can choose the auxiliary weight by integer arithmetic. Put $l=\lfloor\log_2 N\rfloor$ and
\[
 W_i=\max\{1,\lfloor\log_2(Nl^h/m^h)\rfloor\}.
\]
The inner floor can be found by comparisons with powers of two. Its value is $hu/\log 2+O_h(1)$, so $W_i\to\infty$ and $\log W_i=o(u)$. Applying Theorem~\ref{weightedthm} gives both bounds with this single choice.

\subsection{A direct algorithm for two factors}\label{directalgo}
The general construction loses constants in thinning. To retain the finite bound \eqref{fifty} we can derandomize Lemma~\ref{greedy} directly. The point is to count injections by column multiplicities rather than by testing each witness.

Fix $h=2$, $b$ and $k$. Put $\mathcal J=\sum_a Z_a$, $K=\sum_a Z_a^2$, and $c_*=\E K/(r\mu^2)$. At each draw choose a column maximizing the conditional expectation of
\[
                        2c_*\mu \mathcal J-K.
\]
The initial expectation is $c_*r\mu^2>0$, and choosing at least the average keeps this lower bound. At the end $\mathcal J>0$ and
\[
        K\le 2c_*\mu \mathcal J-c_*r\mu^2\le c_* \mathcal J^2/r .
\]
Now $\delta \mathcal J\le\sum_{a\in U}Z_a\le\sqrt{|U|K}$ gives \eqref{greed} deterministically whenever $c_*\le C$.

Here is how to compute all expectations without enumerating the witnesses. Given a partial sample, let $f_j$ be the number of times column $j$ has been drawn, and let $\ell$ draws remain. For a completed sample with multiplicities $n_j$, define
\[
  W_{x,a}(j,n,t)=
  \begin{cases}
    n &\text{if column $j$ in row $x$ shows $a$},\\
    1+nt &\text{if it shows another current target},\\
    1 &\text{otherwise}.
  \end{cases}
\]
Then $Z_{x,a}=[t^{k-1}]\prod_j W_{x,a}(j,n_j,t)$ by choosing one occurrence per symbol. The conditional expectation of $Z_{x,a} Z_{y,a}$ equals
\[
 \frac{\ell!}{N^\ell}[w^\ell t^{k-1}v^{k-1}]\,
 \prod_{j=1}^N\left(\sum_{i=0}^{\ell}\frac{w^i}{i!}
 W_{x,a}(j,f_j+i,t) W_{y,a}(j,f_j+i,v)\right).
\]
The factorials count the orders of the remaining draws. Omitting the second factor and $v$ gives first moments. Truncate after each multiplication at the displayed degrees. This uses polynomially many rational operations of polynomial bit length, since the denominators divide $(\ell!)^N$ before normalization, and the number and size of the summands are each at most $(N+1)^{O(N)}$.

\step{Avoiding parameter choices.}
At each stage try every $2\le k\le b\le r$ and every integer greedy threshold from $1$ to $k$. Also try each pivot row and its $s$ most overlapping other rows for every $s$ from $1$ to $N-1$. Skip choices of zero expected coverage. In this latter experiment, fix the independent column decisions one at a time to keep the ratio of expected cost to expected coverage from increasing. It is computable by the product rule for each symbol's miss probability. The cost includes $s>0$, so choose a branch with positive expected coverage. Include a single-symbol option. Take the best cost per newly served symbol among all candidates.

At the outset and after each step, also record the cost of finishing with one row and a column for each remaining symbol. Return the cheapest completed cover. Sections~\ref{asym} and~\ref{explicit} with weight one bound the ratios and the finishing cost. This gives both bounds in at most $m$ steps.

\section{The finite constant for every group}\label{explicit}
We now prove \eqref{fifty} without a group hypothesis. In fact we bound the sum of the side sizes in every Latin square. The constants are deliberately loose. The choice of $k$ below reserves a power of $N$ for the diagonal term, while $H$ keeps the ordinary-pair exponential bounded.

\begin{proof}[Proof of Theorem~\ref{group}]
The asymptotic and typical assertions follow from Theorem~\ref{box} with $h=2$, since $u=\log L+o(1)$. To prove the finite bound take $m=\lfloor\sqrt N\rfloor$, padding the request set if necessary.

For $3\le N\le\e^{250}$, one row and at most $\sqrt N$ columns suffice. Indeed $50\log L/L\ge1+1/\sqrt N$ on this range. The function $\log L/L$ has no interior minimum. On $[3,100]$ the smaller endpoint value of $50\log L/L$ exceeds $4$. On $[100,\e^{250}]$ it is $50\log(250)/250>1.10$. Now assume $L\ge250$. Use \eqref{mean}--\eqref{momentbound} while $\sqrt N/L<r\le\sqrt N$, with
\[
  b=\lfloor r/L\rfloor,\quad
  k=\left\lfloor\frac L{12\log L}\right\rfloor,\quad
  H=\frac{r}{20 k^2 L^3},\quad S=\lfloor N^{1/8}\rfloor .
\]
Then $k\ge3$, $L/(16\log L)\le k\le L/66$, $B\ge r/(2L)$, and $D=1$. For the lower bound on $k$, use $\lfloor t\rfloor\ge 3t/4$ for $t\ge3$.

\step{Large overlaps.}
For $d=1$, $G_{xy}$ is the actual intersection size. If a row has $S$ other rows with overlap above $H$, we may use any $s\le S$ of them in \eqref{pivotcost}, since all $S$ pass its intersection test. Take $s=\lceil8kr/H\rceil$. Indeed
\[
 s\le161 k^3 L^3\le L^6/1000\le N^{1/8},
 \qquad H/(8k)\ge\sqrt N/L^7\ge N^{1/8}.
\]
For the two exponential comparisons, at $L=250$ one has $L^6/1000<\e^{L/8}$ and $L^7<\e^{3L/8}$. The logarithmic derivatives $6/L$ and $7/L$ stay below $1/8$ and $3/8$, respectively. Thus $s\le S$ and $s\le H/(8k)$. In \eqref{pivotcost} the row charge $4s/H$ and the column charge $4r/(Hs)$ are each at most $1/(2k)$.

\step{Small overlaps.}
Here $\tau=N/B\le2NL/r$, $\theta\le k/r$, $\tau\theta\le L^4$, and $\tau\theta^2 H\le1/10$. Also $M\le\exp(krb/N)\le\exp(k/L)\le2$. As in Section~\ref{asym},
\[
  \mu\ge\frac{Nk}{r}\left(\frac{rB}{kN}\right)^k
        \ge\sqrt N\,(2k L^3)^{-k}\ge N^{1/6},
\]
because $2k\le L$ and $4k\log L\le L/3$. Substitution into \eqref{momentbound} yields
\[
    C\le \e^{1/10}(1+6L^8/\sqrt N)+4N^{-1/24}<6/5 .
\]
Indeed $r/R\le N^{-1/2}$, $\tau\theta^2H\le N/(10r^2 L^2)$ and $(S+1)M/\mu\le4N^{1/8-1/6}$. At $L=250$ the two error terms $6L^8\e^{-L/2}$ and $4\e^{-L/24}$ are each below $10^{-3}$ and decrease thereafter. With $\delta=1/2$, \eqref{greed} covers at least $r/5$ symbols and costs at most $2/k+5/L$ per symbol, including the columns.

Either step costs at most $33\log L/L$ per symbol. For the last $\sqrt N/L$ or fewer symbols, one shared row and a column for each symbol suffice at total cost at most $1+\sqrt N/L$. The combined bound is less than $50\sqrt N\log L/L$.
\end{proof}
For $N=1$ the expression in \eqref{fifty} is undefined, and for $N=2$ it is negative. In either case a single request can be met at cost at most two. The direct algorithm of Section~\ref{directalgo} also attains the finite estimate. Recording the option to finish at every step avoids any need to test a real-valued stopping threshold.

\section{Applications to sets of integers}\label{applications}
\subsection{Prime summands}
There is a classical problem about complements of the primes. Erd\H os~\cite[Theorem~1]{er54} showed that adding a set with counting function $O(\log^2 n)$ to the set of all primes suffices to cover all sufficiently large integers. Kolountzakis~\cite[\S1]{ko} obtained $O(\log n\log\log n)$ for coverage outside a set of density zero. Here the targets are prescribed and may be concentrated in an exceptional set. We must also pay for every prime selected. Thus even for two summands the two costs are measured differently.

In the integer problem the availability of a large set of possible first summands matters more than its density. Restricting an axis to $N^{1-o(1)}$ entries leaves enough rows for the witness count. The following example also avoids any loss from lifting modular sums.

Let $dP$ denote all sums of $d$ elements of $P$, allowing repetition. The following restriction on an additive basis costs nothing in the leading term.
\begin{theorem}\label{primes}
Under \eqref{range}, for every $m$-element set $A\subseteq[2d,N]\cap\mathbb Z$ there exist a set $P$ of primes and a set $D_0$ of nonnegative integers satisfying
\[
      A\subseteq dP+D_0,
      \quad |P|+|D_0|\le(1+o(1))\val_h(N,m),
      \quad |D_0|=o(\val_h(N,m)).
\]
For almost all such $A$, even an unrestricted basis in $\mathbb Z$ for $h$ summands needs $(1-o(1))\val_h(N,m)$ entries.
\end{theorem}
\begin{proof}
Our only information about primes will be the two elementary estimates below. The upper estimate will be useful for the infinite version.
\step{Enough primes by elementary counting.}
Write $\pi(t)$ for the number of primes at most $t$. The largest term in the binomial expansion of $4^n$ is at least $4^n/(2n+1)$. In $\binom{2n}{n}$ the exponent of $p$ is $\sum_{j\ge1}(\lfloor 2n/p^j\rfloor-2\lfloor n/p^j\rfloor)$ by counting multiples in factorials. Every summand is zero or one, so the contribution of each prime is at most $2n$. Hence $\pi(t)\gg t/\log t$ by taking $n=\lfloor t/2\rfloor$.

We will also use $\pi(t)\ll t/\log t$. The primes in $(n,2n]$ divide $\binom{2n}{n}\le4^n$. Summing their logarithms on dyadic intervals up to the next power of two above $t$ gives $\sum_{p\le t}\log p=O(t)$. Split at $\sqrt t$ to get the upper bound. Thus for some absolute $c>0$ there are $\gg t/\log t$ primes in $[ct,t]$ for all large $t$.

\step{A box of representations.}
Take $T=\lfloor N\e^{-2hu} L^{-3h}\rfloor=N^{1-o(1)}$. For targets $a>T$ take every one of $x,z_1,\ldots,z_{d-1}$ from the primes at most $T/(2d)$. Their ranges have size $N^{1-o(1)}$. The last coordinate
\[
                     F(x,a,z)=a-x-\sum_i z_i
\]
lies in $[0,N-1]$ and is separately injective. Pad the target list to size $m$ within $(T,N]$ if needed. Theorem~\ref{box} applies, and the union of the first $d$ sides supplies $P$. The last side is the shift set $D_0$.

We chose $T$ to satisfy two demands. Its logarithm must still be asymptotic to $L$, yet the entire interval below $T$ must admit a cover of negligible cost. This is why a crude construction suffices for the small targets.

\step{Paying for the small targets.}
For a large integer $M$, all targets $M<a\le2M$ can be covered with cost $O_h(M^{1/h}\log M)$. Sample $s=\lceil(2M)^{1/h}\rceil$ entries independently on each of $h$ axes, uniformly among primes up to $M/(2d)$ on the first $d$ axes, and among $0,\ldots,2M-1$ on the last. For fixed $a$ let $V$ count the index tuples giving sum $a$. We have $\E V=s^h/(2M)\asymp_h1$.

Disjoint index tuples are independent. There are $O_h(s^{2h-1})$ ordered pairs of distinct tuples sharing an index. Each has a private index on either side, so conditioning on the other entries bounds joint success by $O_h((\log M/M)^2)$. Thus $\E V^2\le\E V+(\E V)^2+o(1)$. Cauchy--Schwarz gives $\PP(V>0)\gg_h1$. Take independent repetitions, in number a sufficiently large multiple of $\log M$. A union bound over the targets proves the claim.

Sum this estimate over dyadic blocks up to $T$, using the prime $2$ repeated $d$ times and a shift for bounded targets. The cost is $O_h(T^{1/h}L+1)=o(\val_h)$, since $\val_h=(h^2/d)N^{1/h}\e^{-u}u$.

For the lower bound reduce any integer basis modulo $N$. Targets remain distinct. Apply \eqref{prob} with $N-2d+1$ in the probability denominator. Its logarithmic estimate is unchanged.
\end{proof}

In particular, for $m=\lfloor\sqrt N\rfloor$ and targets in $[1,N]$, the maximum minimum size of an integer basis is $(4+o(1))\sqrt N\log\log N/\log N$. The possible target $1$ costs at most the two additional entries $0,1$. If positive summands are desired for targets at least two, one may treat a bounded initial interval separately, since the shifts used for all large targets above are positive. The lower bound allows arbitrary integer summands.

\subsection{A threshold for thin bases}
The finite question recorded as Erd\H os problem~806 was answered by Alon, Bukh and Sudakov~\cite{abs}. The different question recorded as problem~333 asks, for two summands, whether density zero suffices for a basis of counting function $o(\sqrt n)$. The answer is negative, as already follows from the counting obstruction of Erd\H os and Newman~\cite[Theorem~2]{en}. See the problem records~\cite{records}. We ask for a guarantee under a specified upper bound at \emph{every} scale.

Write $A(n)=|A\cap[1,n]|$. For a set $B$ of nonnegative integers, $hB$ consists of sums of exactly $h$ of its members with repetitions allowed.
\begin{theorem}\label{thinbasis}
Fix $h\ge2$. For a nondecreasing function $f:\N\to[0,\infty)$ the following assertions are equivalent.
\begin{enumerate}
\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
\item $f(n)=o(n^{1/h}\log n)$.
\item Every set $A$ of positive integers satisfying $A(n)\le f(n)$ for all $n$ has a basis $B\subseteq\mathbb Z_{\ge0}$ with $A\subseteq hB$ and $B(n)=o(n^{1/h})$.
\end{enumerate}
Under the first assertion we can also require that all sufficiently large targets use $h-1$ prime summands in $B$.
\end{theorem}

The endpoint is suggested by the finite answer. Dividing $\val_h(N,m)$ by $N^{1/h}$ leaves a constant times $u\e^{-u}$. We can force this to tend to zero in the range approaching $N^{1/h}\log N$ from below. When $m$ is a fixed fraction of that scale, a direct count instead forces a positive fraction of $N^{1/h}$ entries. To transfer the upper estimate to an infinite union, the summands must also stay away from the origin.

\begin{proof}
\step{Below the threshold.}
For a dyadic $M$, use $N=2M$ and pad the targets in $(M,2M]$ to
\[
     m=\left\lceil\max\{f(N),N^{1/h}\}\right\rceil.
\]
For large $M$ this fits in the block and \eqref{range} holds. Use the prime construction of Theorem~\ref{primes} with the first $d$ coordinates in $[cM/(2d),M/(2d)]$, restricted to primes. The shift lies between $M/2$ and $2M$. Thus all entries are comparable to $M$, and Theorem~\ref{box}, with last alphabet $\{0,\ldots,2M-1\}$, gives cost $O_h(N^{1/h}u\e^{-u})=o(M^{1/h})$.

Take the union over the blocks and add $0$ and the finitely many omitted targets. Only blocks with $M\le(2d/c)n$ contribute to $B(n)$. For any $\eta>0$, all sufficiently large such blocks cost at most $\eta M^{1/h}$ each, summing to $O_h(\eta n^{1/h})$ by a geometric series. This proves the requisite limit.

\step{At and above the threshold.}
If the first assertion fails, there are some $\alpha>0$ and arbitrarily large $N$ with $f(N)\ge2\alpha N^{1/h}\log N$. Set $m=\lfloor\alpha N^{1/h}\log N\rfloor$. Choose $0<\gamma<1$ so small that
\[
             \frac{d}{h}\gamma+\alpha h\log\gamma<0.
\]
Some $m$-subset of $(N,2N]$ requires more than $q=\lfloor\gamma N^{1/h}\rfloor$ nonnegative basis entries in $[0,2N]$. Indeed, the fraction covered by any such choice is bounded, after a union bound, by $(q+1)(\e(2N+1)/q)^q(q^h/N)^m$. Its logarithm divided by $N^{1/h}\log N$ tends to the negative quantity above.

Take disjoint blocks along this sequence, making the sum of all earlier target counts at most $m$ at each new block. The union satisfies the envelope by monotonicity. Yet along these endpoints $B(2N)\ge q$ for every nonnegative basis, since entries above $2N$ cannot help and $0$ adds at most one entry. This disproves the second assertion when the first fails. 
\end{proof}
This is a sharp guarantee for a class of sets. It does not characterize individual sets admitting thin bases. 

\section{Further questions}
The count in Lemma~\ref{lower} uses only the number of lists and the maximum number of outputs. At $m\sim cN^{1/h}\log N$ it gives a lower bound of order $N^{1/h}$, but the term $h\log J$ can no longer be discarded. Is there a limiting worst-case constant depending only on $h$ and $c$ for full Latin hypercubes? Even for two factors the present proof loses its asymptotic precision when the witness length remains bounded.

Corollary~\ref{budget} distinguishes column budgets differing by a fixed power of $\log N$. For $m=\lfloor\sqrt N\rfloor$, the budgets $\lfloor\sqrt N/(L(\log L)^c)\rfloor$ with fixed $c\ge0$ all give the same leading constant. What is the second term in the worst-case row count, and how does it depend on $c$?

Finally, a set in a group is $k$-universal if it contains a left translate of every $k$-element set. The question of Alon, Bukh and Sudakov~\cite{abs} concerning a bound $C_k|G|^{1-1/k}$ asks for one set fixed before the targets are known. Choosing new lists after seeing the targets, as we do here, does not answer it.

\end{document}